\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={CM comparisons and polynomial defects for the central binomial transform of Zagier's sequence W},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]
\title[CM comparisons and polynomial defects]{CM comparisons and polynomial defects for the central binomial transform of Zagier's sequence \texorpdfstring{$W$}{W}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 29, 2026}
\subjclass[2020]{Primary 11A07, 11F33. Secondary 11B65, 11G15}
\keywords{Ap\'ery-like numbers, supercongruences, complex multiplication, Hecke polynomial, Frobenius}
\begin{document}
\begin{abstract}
At nine rational values of the Weber function we compare two truncated periods modulo the square of an odd prime.
The comparison contains the seven cases in Zhi-Hong Sun's Conjecture~4.28. We also lift the associated quadratic-form evaluations on their original prime ranges. At a split prime a matrix modulo three determines the sign of the unit root. At a regular inert prime a differential identity lifts a zero of either period. For the cubic modular cover we compute the exact degrees and leading coefficients of two polynomials measuring the error of truncation. The second polynomial gives a correction modulo the fourth power of a split prime.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Zhi-Hong Sun \cite[Theorems 2.3--2.10, Conjecture 4.28]{Sun} asked how well an identity between two infinite series survives truncation. In his notation, put
\[
 W_n=\sum_{0\le 3i\le n}\binom{2i}i\binom{3i}i\binom n{3i}(-3)^{n-3i},
 \qquad
 a_n=\binom{2n}n W_n,\qquad
 g_n=\binom{2n}n\binom{3n}n\binom{6n}{3n}.
\]
Write $F(z)=\sum_{n\ge0}a_nz^n$ and $G(u)=\sum_{n\ge0}g_nu^n$.
For a prime $p$ their truncations are
\[
 P(z)=\sum_{n=0}^{p-1}a_nz^n,\qquad Q(u)=\sum_{n=0}^{p-1}g_nu^n.
\]
For $b\ne0,12$ write $z_b=(b-12)^{-1}$ and $u_b=b^{-3}$. The change of variable $u=(z/(1+12z))^3$ carries $z_b$ to $u_b$.
A binomial expansion relates $P$ to $Q$ modulo $p$. The second digit depends on the choice of $b$.

\subsection*{Main results}
Let $\leg{\cdot}{p}$ denote the Legendre symbol at an odd prime. Set
\[
 \mathcal B=\{-640320,-5280,-960,-96,-32,20,255,-15,66\}.
\]
\begin{introtheorem}[Nine comparisons]\label{nine}
For every $b\in\mathcal B$ and odd prime $p\nmid b(b-12)$,
\[
 P(z_b)\equiv\leg{b(b-12)}p Q(u_b)\pmod{p^2}.
\]
\proofto{finish}
\end{introtheorem}
The first seven values in the displayed order are exactly those of Sun's Conjecture~4.28. The other two appear in the trace problem. In the next table $-D$ is the discriminant of the complex multiplication (CM) order, $\eta_p=\leg p3$ for $p>3$, and $t^2$ is specified in the split case. The excluded primes apply only to the trace formula.
\begin{equation}\label{table}
\begin{array}{c|r|r|c|l|l}
\text{Sun}& b&D&\epsilon&t^2,\ \text{representation}&\text{excluded}\\ \hline
2.3&66&16&\eta_p&4x^2,\ p=x^2+4y^2&2,3\\
2.4&20&8&1&4x^2,\ p=x^2+2y^2&2,3\\
2.5&-15&7&\eta_p&4x^2,\ p=x^2+7y^2&2,3,7\\
2.5&255&28&\eta_p&4x^2,\ p=x^2+7y^2&2,3,7\\
2.6&-32&11&1&x^2,\ 4p=x^2+11y^2&2,11\\
2.7&-96&19&\eta_p&x^2,\ 4p=x^2+19y^2&2,3,19\\
2.8&-960&43&\eta_p&x^2,\ 4p=x^2+43y^2&2,3,43\\
2.9&-5280&67&\eta_p&x^2,\ 4p=x^2+67y^2&2,3,7,67\\
2.10&-640320&163&\eta_p&x^2,\ 4p=x^2+163y^2&2,3,7,11,163
\end{array}
\end{equation}
\begin{introtheorem}[Trace evaluations]\label{traces}
For each row of \eqref{table} and every prime outside its excluded set, choose any representation in integers $x,y$ shown there when $\leg{-D}p=1$. Then
\[
 \epsilon P(z_b)\equiv
 \begin{cases}t^2-2p&\text{if }\leg{-D}p=1,\\
 0&\text{if }\leg{-D}p=-1
 \end{cases}\pmod{p^2}.
\]
\proofto{finish}
\end{introtheorem}
In particular the final sentence of Sun's Conjecture~4.28 concerns rows 2.4--2.10, including values where $Q(u_b)$ is undefined modulo $p$. Quadratic reciprocity gives $\eta_p=\leg{-3}p$ for $p>3$.

For the error terms define an integral power series $z(q)$ and its compositional inverse $q(z)$ by
\[
 E(q)=1+240\sum_{n\ge1}\Big(\sum_{m\mid n}m^3\Big)q^{3n},
 \quad
 z(q)=\frac{q}{E(q)\prod_{n\ge1}(1-q^{3n})^{-8}-12q}.
\]
The notation $z(q)$ denotes a function when the argument is displayed, with $z$ alone its independent coordinate. Set
\[
 X(z)=\frac{F(z)}{F(z(q(z)^p))},\qquad h=(p-1)/2,
 \quad d=h+\mathbf1_{p\equiv3\pmod4},\qquad s=2h-d.
\]
Bars denote reduction modulo $p$ and $\lc$ denotes the highest nonzero coefficient, including over $\Z/p^2\Z$.
\begin{introtheorem}[Degrees and top coefficients]\label{degrees}
For every prime $p>3$ there are unique $R_p\in\F_p[z]$ and $J_p\in(\Z/p^2\Z)[z]$ satisfying coefficientwise
\[
 X-P\equiv p^2 z^p R_p\pmod{p^3},\qquad
 P(X-P)\equiv p^2 z^p J_p\pmod{p^4}.
\]
Writing $\alpha=\overline a_s$, one has $\overline J_p=\overline P R_p$ and
\[
\begin{array}{c|cccc}
 &\overline P&R_p&\overline J_p&J_p\\\hline
 \deg&s&d-1&p-2&2h+d-1\\
 \lc&\alpha\ne0&\alpha^{-1}&1&-2p\eta_p\alpha^{-1}
\end{array}
\]
where the last entry uses any lift of $\alpha^{-1}$. \proofto{exact}
\end{introtheorem}
\begin{introcorollary}[A fourth-order correction]\label{correction}
For $p>3$ in a split row of Theorem~\ref{traces}, $P(z_b)$ is a unit and
\[
 \epsilon P(z_b)\equiv
 t^2-2p-\frac{p^2}{t^2}-\frac{2p^3}{t^4}
 -\epsilon p^2 z_b^p\frac{J_p(z_b)}{P(z_b)}\pmod{p^4}.
\]
\proofto{correct}
\end{introcorollary}

\subsection*{Relation to previous results}
Beukers \cite[Theorem 1.26 and \S6]{Beu} evaluates the sextic period up to sign at split CM points to precision $p^3$. We only need its square modulo $p^2$ and include a proof at that precision.
The cubic quotient, the estimate $\deg R_p\le h$, and the split evaluations of $P$ at $b=-15,66$ to precision $p^3$ occur in our earlier work \cite[Theorem 26.1 and \S26.4]{Prev}. In particular those two split evaluations in Theorem~\ref{traces} are weaker consequences. The proof below gives one sign calculation for the entire table and treats the exceptional primes separately. It also identifies the leading terms at two precisions and transports the second defect to all split rows. We make no claim of priority for the constituent evaluations.

\section{Proof strategy and dependencies}
We first compare the periods modulo $p$. When this residue vanishes, a differential identity controls the next digit. For a unit residue the determinant-$p$ matrices on the cubic cover select signed roots of a polynomial. The same polynomial controls the two highest coefficients needed for the corrections.
\begin{center}
\begin{tikzpicture}[node distance=6mm and 3mm,every node/.style={draw,thin,rounded corners=2pt,align=center,font=\small,text width=37mm,minimum height=10mm,inner sep=3pt},
 ex/.style={dashed,draw=citeblue},goal/.style={thick,fill=gray!10},
 arr/.style={-{Stealth[length=1.8mm]},thin}]
\node[ex] (sun) {Sun \cite{Sun}\\residues, reflection};
\node[right=of sun,ex] (base) {Beukers \cite{Beu}\\cubic quotient \cite{Prev}};
\node[right=of base,ex] (cox) {Weber values\\Cox \cite{Cox}};
\node[below=of sun] (inert) {Lemmas \ref{trans}, \ref{zero}\\inert primes};
\node[below=of base] (mod) {Lemmas \ref{modular}, \ref{hecke}\\Hecke polynomials};
\node[below=of cox] (cm) {Lemma \ref{matrix}\\matrix signs};
\node[below=of mod] (split) {Proposition \ref{units}\\split primes};
\node[below=of inert] (exc) {Section \ref{finish}\\exceptional sums};
\node[below=of cm] (pole) {Lemma \ref{pole}\\elliptic pole};
\node[below=of exc,goal] (ab) {Theorems \ref{nine}, \ref{traces}\\two digits};
\node[below=of pole,goal] (c) {Theorem \ref{degrees}\\exact degrees};
\node[below=of split,goal] (d) {Corollary \ref{correction}\\fourth digit};
\foreach \a/\b in {sun/inert,base/mod,cox/cm,mod/split,cm/split,cm/pole,exc/ab,split/ab,pole/c,split/d,c/d}
 \draw[arr] (\a)--(\b);
\draw[arr] (inert.west)--++(-3mm,0)|-(ab.west);
\end{tikzpicture}
\end{center}
Dashed boxes give external inputs or earlier constructions and heavy borders mark the conclusions. Lemma~\ref{pole} also uses the degree bound in Lemma~\ref{hecke}. Lemma~\ref{trans} supplies the sign in Proposition~\ref{units}. The proof of Theorem~\ref{degrees} uses Sun's reflection and the coefficient bounds of Lemma~\ref{hecke}. Corollary~\ref{correction} uses the exact root in Proposition~\ref{units}, before reducing it modulo $p^2$.

\section{The binomial transform and regular zeros}
\begin{lemma}\label{trans}
With $u=(z/(1+12z))^3$ one has
\[
 F(z)=(1+12z)^{-1/2}G(u),\qquad
 P(z)\equiv(1+12z)^h Q(u)\pmod p.
\]
The latter expression is a polynomial after reduction.
\end{lemma}
\begin{proof}
In the defining sum for $F$ fix $i$ and put $n=3i+m$. The factorial identity
\[
 \binom{2n}n\binom n{3i}
 =\binom{6i}{3i}\frac{4^m(3i+1/2)_m}{m!}
\]
uses the rising factorial $(x)_m=\prod_{j=0}^{m-1}(x+j)$. Summing in $m$ gives $(1+12z)^{-3i-1/2}$ and proves the first identity. For $0\le n<p$, $\binom{2n}n\equiv(-4)^n\binom hn$ by expanding $\binom{-1/2}n$. Substitute this in $P$ and use
$\binom hn\binom n{3i}=\binom h{3i}\binom{h-3i}{n-3i}$. The sum over $n$ gives the factor $(1+12z)^{h-3i}$ and the factor $(-4)^{3i}\binom h{3i}$ reduces to $\binom{6i}{3i}$. For $i<p$,
\[
 v_p(g_i)=\lfloor 6i/p\rfloor-\lfloor 3i/p\rfloor
\]
by $g_i=(6i)!/((3i)!\,i!^3)$, interpreting the formula here for $p>3$ (at $p=5$, $6i<25$). Thus terms with $3i>h$ vanish. For $p=3$ the two omitted coefficients $g_1,g_2$ are multiples of three by inspection. This gives the finite identity, in agreement with the specialization of \cite[Lemma 2.4]{Sun}.
\end{proof}

\begin{lemma}\label{zero}
Let $p>3$ and $Y=P$ or $Q$, with respective argument $x=z$ or $u$. Define
\[
\begin{array}{c|c|c}
Y&A(x)&D_0(x)\\\hline
 P&1+36x+432x^2&12x+324x^2\\
 Q&1-1728x&-240x
\end{array}
\]
If $x_0\in\Z_p$, $x_0A(x_0)$ is a unit and $Y(x_0)\equiv0\bmod p$, then
\[
 Y(x_0)\equiv0\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Set $\theta=x\,d/dx$. In both cases take
\[
 L=A\theta^3+\tfrac32(\theta A)\theta^2+(D_0+\tfrac12\theta^2 A)\theta+\tfrac12\theta D_0.
\]
For $P$ the recurrence recalled in \cite[proof of Corollary 3.1]{Sun} is
\[
 (n+1)^2 W_{n+1}=-(9n(n+1)+3)W_n-27n^2 W_{n-1}.
\]
Multiplying by $(n+1)\binom{2n+2}{n+1}$ gives
\[
 (n+1)^3 a_{n+1}=-2(2n+1)(9n(n+1)+3)a_n-108n(4n^2-1)a_{n-1},
\]
where the last term is zero for $n=0$. For $Q$ the factorial ratio gives
$(n+1)^3 g_{n+1}=24(6n+1)(2n+1)(6n+5)g_n$.
Expanding the two operators thus obtained gives precisely $L$ above. At degree $p$ truncation omits the term from $\theta^3$. At degree $p+1$ only the quadratic part can remain. Therefore
\[
 LY=E_0 x^p+E_1 x^{p+1},\qquad
 (E_0,E_1)=
 \begin{cases}(-p^3a_p,108p(4p^2-1)a_{p-1})&Y=P,\\
 (-p^3g_p,0)&Y=Q.
 \end{cases}
\]
The central binomial coefficient makes $p\mid a_{p-1}$. Define
\[
 I=A\{2Y\theta^2Y-(\theta Y)^2\}+(\theta A)Y\theta Y+D_0 Y^2.
\]
The product rule cancels the terms in $(\theta Y)(\theta^2Y)$ and $(\theta A)(\theta Y)^2$, giving $\theta I=2YLY$. Since $I(0)=0$, writing $Y=\sum y_kx^k$ gives
\[
 I=2E_0 x^p\sum_{k<p}\frac{y_kx^k}{p+k}
    +2E_1x^{p+1}\sum_{k<p}\frac{y_kx^k}{p+1+k}\equiv0\pmod{p^2}.
\]
In the first sum only $k=0$ loses a factor of $p$. In the second sum only $k=p-1$ does, and either $E_1=0$ or $p\mid y_{p-1}$.

Evaluating modulo $p$ shows that $(\theta Y)(x_0)$ vanishes modulo $p$. The reduction of $Y$ has degree less than $p$ and constant term one. A root of multiplicity $m\ge3$ would give in $LY$ a nonzero term of order $m-3$ at that point, from the leading coefficient $x_0^3 A(x_0)m(m-1)(m-2)$ times the first nonzero Taylor coefficient. This contradicts $LY\equiv0\bmod p$. The root is double, so $\theta^2Y(x_0)$ is a unit. In $I(x_0)$ all terms except $2AY\theta^2Y$ vanish modulo $p^2$, proving the assertion.
\end{proof}

\section{Two Hecke polynomials}
We use the method of \cite[\S6]{Beu} with the cubic form from \cite[\S26.4]{Prev}. We give the common construction for weights two and four since the leading coefficients require more than the congruence modulo $p^2$.

\begin{lemma}\label{modular}
Let $q=e^{2\pi i\tau/3}$ for $\Im\tau>0$. With $j$ the classical modular invariant, $E_4=E(q)$ and $\eta$ the Dedekind eta function, put
\[
 J=E_4/\eta^8,\qquad z=(J-12)^{-1},\qquad u=j^{-1}.
\]
Then $J^3=j$, the expansion of $z$ is $z(q)$ above, and
\[
 G(u)^2=E_4,\qquad \Theta^2=E_4-12\eta^8,\qquad \Theta=F(z)
\]
as expansions at the cusp. The normalized square root $\Theta$ continues to a holomorphic form of weight two with sign character on $\Gamma$, the inverse image of the Klein four group $V$ in $\mathrm{PSL}_2(\F_3)$. Its only zeros are simple in the upper half-plane above $J=12$. Its character is trivial exactly on the inverse image of $\{1,\overline S\}$, with $S\tau=-1/\tau$.
\end{lemma}
\begin{proof}
The identities $\eta^{24}=\Delta$, $j=E_4^3/\Delta$ and the product expansion of $\eta$ give the coordinates. The signature-six parametrization $G(1/j)^2=E_4$ is given in \cite[discussion preceding Theorem 1.26]{Beu}, with coefficients $g_n$ by their factorial ratio. Lemma~\ref{trans} gives the asserted square of $\Theta$ since $1+12z=J/(J-12)$.

Write $T\tau=\tau+1$ and $\zeta_3=e^{2\pi i/3}$. The transformations of $\eta$ and $E_4$ give $J(S\tau)=J(\tau)$ and $J(T\tau)=\zeta_3^{-1}J(\tau)$, as for Weber's $\gamma_2$ in \cite[\S12]{Cox}. On the projective line over $\F_3$, the images of $S,T$ act as a double transposition and a three-cycle. They generate the alternating group of order twelve. Its quotient by $V$ is cyclic of order three, so the kernel of the transformation rule is $\Gamma$. The map to the $j$-line has degree three, and $J^3=j$ then makes $J$ a coordinate. There is one cusp of width three.

The elliptic points above $j=1728$ are represented by $T^r i$, $r=0,1,2$, each of order two, and $J(i)=12$ by positivity. Thus $J-12$ has a double zero in $\tau$ at $i$ and its translates by $\Gamma$. Since $\eta$ has no upper half-plane zeros, the square root of $\eta^8(J-12)$ continues there by even multiplicities and simple connectedness. It is regular at the cusp with value one.
Its weight-two slash by an element of $\Gamma$ can differ only by a constant sign. For the generators $T^rST^{-r}$ the weight-two factor at the fixed point is $-1$. The simple zero for $r=0$ contributes a further $-1$ from the derivative of the transformation there. The signs are therefore $+,-,-$. To see generation, rewrite words in $S,T$ using coset representatives $1,T,T^2$. The additional generator $T^3$ is eliminated by $(ST)^3=1$ in the projective group. The involutions map to the three nonidentity elements of $V$, giving the character claimed.
\end{proof}

For $p>3$ put
\[
 \mathcal A=\left\{
 \begin{pmatrix}p&0\\0&1\end{pmatrix}\right\}
 \cup\left\{\begin{pmatrix}1&3i\\0&p\end{pmatrix}:0\le i<p\right\}.
\]
For a form $f$ of weight $k$ and $\alpha=\left(\begin{smallmatrix}a&b\\c&d_0\end{smallmatrix}\right)$ of positive determinant set
$f|_k\alpha=(\det\alpha)^{k/2}(c\tau+d_0)^{-k}f(\alpha\tau)$.

\begin{lemma}\label{hecke}
Use either $(f,k,v)=(\Theta,2,z)$ or $(E_4,4,u)$. Define
\[
 \mathcal T_f(Y,v)=p^{kp}\prod_{\alpha\in\mathcal A}
 \left(1-Y\frac{f|_k\alpha}{p^{k/2}f}\right)
 =\sum_{\ell=0}^{p+1}T_\ell(v)Y^\ell.
\]
The coefficients are in $\Z[v]$ and have degrees at most $\lfloor\ell/2\rfloor$ for $\Theta$ and $\lfloor\ell/3\rfloor$ for $E_4$. In either case, writing $A_*=T_p$, $B=T_{p+1}$ and $C=T_{p-1}$,
\[
 B\equiv1\pmod p,\qquad C\equiv0\pmod{p^3},\qquad
 T_\ell\equiv0\pmod{p^4}\quad(\ell\le p-2).
\]
One has the polynomial congruences
\[
 -A_*(2-B)\equiv
 \begin{cases} P(z)&f=\Theta,\\Q(u)^2&f=E_4\end{cases}
 \pmod{p^2}.
\]
Any unit root at an integral argument in a $p$-adic field reduces to the indicated expression modulo $p^2$.
\end{lemma}
\begin{proof}
The matrices represent the left $\mathrm{SL}_2(\Z)$-classes of integral matrices of determinant $p$. Indeed their row lattices reduce to the $p+1$ lines over $\F_p$ and any index-$p$ lattice is the inverse image of such a line. Right multiplication by $\gamma$ of determinant one thus gives $\alpha\gamma=\gamma'\alpha'$ with $\alpha'\in\mathcal A$. In the cubic case the representatives all reduce projectively modulo three to $D_p=\operatorname{diag}(p,1)$. If $\gamma\in\Gamma$ then
$\overline{\gamma'}=D_p\overline\gamma D_p^{-1}\in V$ since $V$ is normal in the full permutation group on four letters. This conjugation fixes $\overline S$ and preserves the sign character. Thus the factors are permuted. In weight four invariance holds under the full modular group.

The denominator can give poles only at the zeros of $f$. For $\Theta$ the simple zero at $i$ has stabilizer of order two, and for $E_4$ the simple zero over $j=0$ has stabilizer of order three. The latter follows also from $E_4^3=j\Delta$ and the local order of $j$. No pole occurs at the cusp. Thus the invariant coefficients are polynomials in the respective coordinates with the asserted bounds by counting the $\ell$ denominator factors.

For the cusp calculation let $w=q$ for $\Theta$ and $w=q^3$ for $E_4$, and let $f_0(w)$ denote the normalized expansion. The ratios in the product are
\[
 \frac{f_0(w^p)}{f_0(w)},\qquad
 \frac{H_i}{p^k f_0(w)},\qquad H_i=f_0(\zeta_p^i w^{1/p})
 \quad (0\le i<p),
\]
where $\zeta_p=e^{2\pi i/p}$. The shifts $3i$ permute the residues in the width-one case. The $H_i$ are integral with constant term one. The symmetric product is invariant under cyclotomic Galois conjugation and multiplication of $w^{1/p}$ by $\zeta_p$. Clearing the $p$-powers yields integer coefficients in $w$, hence in $v$ since $v=w+O(w^2)$ has an integral inverse. For $\ell\le p-2$ at least $2k$ powers of $p$ remain. For $C$, terms selecting the first ratio also retain at least $2k$ powers. The other terms sum to
\[
 p^k f_0(w)^{1-p}\bigg(\prod_i H_i\bigg)\sum_i H_i^{-1}.
\]
The last sum is in $p\Z[[w]]$, since only indices divisible by $p$ in $1/f_0$ survive the sum over roots of unity. Finally
\[
 B=f_0(w^p)\prod_i H_i\big/f_0(w)^{p+1}.
\]
Reducing at $1-\zeta_p$ makes the product $f_0(w^{1/p})^p=f_0(w)$ in characteristic $p$, giving $B\equiv1\bmod p$ by integrality.

At a unit root division of the equation by the $p$th power of that root gives $Y\equiv-A_*/B\equiv-A_*(2-B)\bmod p^2$. This applies to the formal root $f_0(w)/f_0(w^p)$, since the first factor vanishes. In weight four the degree bound for the right side is
$\lfloor p/3\rfloor+\lfloor(p+1)/3\rfloor<p$. The root agrees below degree $p$ with $G(u)^2$. Also $p^2\mid g_i$ for $h<i<p$ by the valuation in Lemma~\ref{trans}, so $Q^2$ has degree at most $2h<p$ modulo $p^2$.

In weight two the bound is $h+(h+1)=p$, and the formal root is $X(z)$. Through degree $p-1$ it equals $P$, with coefficient $a_p-a_1$ at degree $p$. To settle this endpoint, note that
\[
 W_p=[(xyz)^p]\big(x^3+y^3+z^3-3xyz\big)^p
 =[(xyz)^p]\prod_{i=0}^2(x+\zeta_3^i y+\zeta_3^{2i}z)^p.
\]
Each mixed choice in a factor contributes a multiple of $p$. Exactly one mixed choice cannot give the target, since the other two leave an exponent vector divisible by $p$ of total degree $p$. All pure choices together contribute $-3$ by the original factorization with $\zeta_3^p$ in place of $\zeta_3$. Hence $W_p\equiv-3\bmod p^2$ (a rational integer divisible by $p^2$ in $\Z[\zeta_3]$ is divisible by $p^2$ in $\Z$). Also $\binom{2p}p=2\prod_{\ell=1}^{p-1}(1+p/\ell)\equiv2\bmod p^2$ by pairing $\ell$ with $p-\ell$. This kills the degree-$p$ term and proves the polynomial congruences.
\end{proof}

\section{Selecting the CM root}
\begin{lemma}\label{matrix}
Suppose $\tau$ has positive imaginary part and satisfies $\tau^2-L\tau+N=0$ with $L,N\in\Z$, $3\mid L$ and $3\nmid N$. If $\lambda=a+c\tau$ with $a,c\in\Z$ has norm $p>3$ prime, then
\[
 M=\begin{pmatrix}a+cL&-cN\\c&a\end{pmatrix}=\gamma\alpha,\quad
 \alpha\in\mathcal A,\quad\gamma\in\Gamma.
\]
The weight-two sign of $\gamma$ is $1$ for $N\equiv-1\bmod3$ and $\eta_p$ for $N\equiv1\bmod3$.
\end{lemma}
\begin{proof}
The determinant is $a^2+acL+c^2N=p$ and $M\tau=\tau$. The left class decomposition in Lemma~\ref{hecke} gives $\gamma\in\mathrm{SL}_2(\Z)$ with reduction $M D_p^{-1}$. If $N\equiv-1\bmod3$ then $p\equiv a^2-c^2$, and exactly one of $a,c$ vanishes modulo three. For $c=0\bmod3$ one gets a scalar, and for $a=0\bmod3$ one gets projectively $S$. If $N\equiv1\bmod3$ and $p\equiv1\bmod3$ the same two projective possibilities follow from $a^2+c^2\equiv1$. If both are nonzero modulo three, then $N\equiv1$ and $p\equiv-1$. The reduction of $\gamma$ has trace zero, determinant one and nonzero diagonal entries. Its projective order is two by Cayley--Hamilton, so it lies in $V$ and differs from $\overline S$. Apply Lemma~\ref{modular}.
\end{proof}

\begin{proposition}\label{units}
For a split row of \eqref{table} with $p>3$ there is an algebraic integer $\lambda$ in the corresponding imaginary quadratic order, of norm $p$ and trace $t$, together with an embedding of its field into $\Q_p$ under which $\lambda$ is a unit and
\[
 \mathcal T_\Theta(\epsilon\lambda^2,z_b)=0,\qquad
 P(z_b)\equiv\epsilon\lambda^2\pmod{p^2}.
\]
When $p\nmid b$ one also has $Q(u_b)^2\equiv\lambda^4\bmod p^2$.
\end{proposition}
\begin{proof}
Take $\tau=\sqrt{-D}/2$ when $4\mid D$ and $\tau=(3+\sqrt{-D})/2$ otherwise. Weber's table \cite[(12.20)]{Cox} gives $J(\tau)=b$ for all nine rows. In the first case $(L,N)=(0,D/4)$, in the second $(L,N)=(3,(9+D)/4)$. Thus $N\equiv-1\bmod3$ exactly for $D=8,11$.

The split representations in \eqref{table} are those of \cite[Theorems 2.3--2.10]{Sun}. Use $\lambda=x+y\tau$ for $4\mid D$, $\lambda=x+y\sqrt{-7}$ for $D=7$, and $\lambda=(x+y\sqrt{-D})/2$ otherwise. In the last case $x,y$ have the same parity since $x^2+Dy^2=4p$ and $D\equiv3\bmod4$. Hence $\lambda$ lies in $\Z+\Z\tau$ in every case, has norm $p$ and trace $t$ with the specified square. Here $t$ is a unit since $p\nmid D$, and divisibility of $x$ by $p$ would force $p\mid y$ and then $p^2\mid 4p$. Choose the embedding in $\Q_p$ making $\lambda$ a unit. Indeed the polynomial $U^2-tU+p$ has the two distinct simple roots $0,t$ modulo $p$.

By Lemma~\ref{matrix}, $M=\gamma\alpha$ with character $\epsilon$. At $\tau$ the weight-two transformation gives
\[
 \epsilon(\Theta|_2\alpha)(\tau)=(\Theta|_2 M)(\tau)=p\Theta(\tau)/\lambda^2.
\]
The value $\Theta(\tau)$ is nonzero since $b\ne12$. This proves the exact root assertion, first over $\C$ and then algebraically because the polynomial has integer coefficients and $z_b$ is rational. For weight four $E_4|_4\alpha=E_4|_4 M$ and $E_4(\tau)\ne0$ since $b\ne0$. The same substitution gives the root $\lambda^4$ in the weight-four polynomial at $u_b$. Lemma~\ref{hecke} gives both congruences whenever the respective arguments are integral. This evaluates polynomials only and requires no convergence of the series at a CM argument.
\end{proof}

\section{Proof of the comparisons and trace formulas}\label{finish}
First take a split prime $p>3$ in \eqref{table}. Write $\lambda'=p/\lambda$ for the conjugate CM factor. Proposition~\ref{units} gives
\[
 \epsilon P(z_b)\equiv \lambda^2=t^2-2p-(\lambda')^2
 \equiv t^2-2p\pmod{p^2}.
\]
If $p\nmid b$ then $P^2\equiv Q^2\bmod p^2$ at the given arguments and both values are units. Lemma~\ref{trans} determines their ratio modulo $p$ as
$(b/(b-12))^h\equiv\leg{b(b-12)}p$. The opposite factor in the difference of squares is a unit because $p$ is odd. This proves the comparison at these primes.

For inert primes $p>3$ in \eqref{table}, the first digit of $P(z_b)$ is zero by Sun's Theorems 2.3--2.10 \cite{Sun}. The relevant polynomial factors from Lemma~\ref{zero} are
\[
 A(z_b)=\frac{B_b}{(b-12)^2},\qquad
 1-1728u_b=\frac{(b-12)B_b}{b^3},\qquad B_b=b^2+12b+144 .
\]
If $p\nmid B_b$, the lemma therefore lifts the zero of $P$ irrespective of whether $p\mid b$. If $p\nmid b$, Lemma~\ref{trans} then gives a zero of $Q$ modulo $p$, which lifts by the same argument. This proves both claims in the regular inert case.

For clarity, the finite exceptional set can be obtained by division of the integers in the following table. The last two columns give the odd prime factors of $b-12$ and $B_b$ respectively, omitting $3$ in the last column.
\[
\begin{array}{r|r|l|l}
 b& b-12 & \text{odd factors of }b-12&\text{factors of }B_b\text{ above }3\\\hline
66&54&3&7\\
20&8&\varnothing&7\\
-15&-27&3&7\\
255&243&3&7,19\\
-32&-44&11&7\\
-96&-108&3&19\\
-960&-972&3&7,43\\
-5280&-5292&3,7&31,67\\
-640320&-640332&3,7,11&19,127,163
\end{array}
\]
This also shows that every admissible ramified prime for Theorem~\ref{nine} is included. At the following pairs both residues are zero modulo $p^2$:
\[
 (66,7),(20,7),(255,19),(-32,7),(-960,7),
 (-5280,31),(-640320,19),(-640320,127).
\]
These primes are inert, as seen by reducing $-D$ in each row. For the other pairs, including $p=3$ when admissible, the least residues are
\[
\begin{array}{r|r|r|r|r}
 b&p&\leg{b(b-12)}p&P(z_b)&Q(u_b)\\\hline
-15&7&-1&42&7\\
255&7&1&42&42\\
-96&19&-1&342&19\\
-960&43&-1&1806&43\\
-5280&67&-1&4422&67\\
-640320&163&-1&26406&163\\
-32&3&1&4&4\\
20&3&1&7&7
\end{array}
\]
For a reproducible finite verification of both displays initialize $A=B=0$ and for $k=p-1,p-2,\ldots,0$ replace
\[
 A\gets (b-12)^{-1}A+\binom{2k}k\sum_{3i\le k}\binom{2i}i\binom{3i}i
 \binom k{3i}(-3)^{k-3i},\qquad B\gets b^{-3}B+g_k
 \pmod{p^2}.
\]
The sums use $i\ge0$. After index $k$, the two accumulators are the tails with exponents shifted down by $k$, by descending induction. All binomial coefficients may be computed by Pascal addition. The two columns give $A,B$ after index zero. The first six rows are excluded from the trace formula, and the last two include only one trace case, namely $b=-32$, where $12=1+11$ and $4\equiv 1-6\bmod9$.

Thus the trace domains also include every admissible $p\mid b$. For these cases $p>3$ and $B_b\equiv144\bmod p$ is a unit. The only primes omitted in a trace row besides $2,3$ and divisors of $b-12$ are ramified and have been covered for the comparison. This completes Theorems~\ref{nine} and~\ref{traces}.\qed

\section{Exact degrees on the cubic cover}\label{exact}
Use $A_*,B,C$ exclusively for the weight-two polynomial in Lemma~\ref{hecke}. The first improvement concerns the degree of $B$ before reduction.

\begin{lemma}\label{pole}
One has $\deg B\le d$, $\deg\overline P\le s$ and
\[
 a_{2h}/p\equiv-\eta_p\pmod p.
\]
\end{lemma}
\begin{proof}
For $p\equiv3\bmod4$ the bound on $B$ is just Lemma~\ref{hecke}. For $p\equiv1\bmod4$ write $p=a^2+c^2$ by the sum of two squares theorem. Apply Lemma~\ref{matrix} with $\tau=i$ and the two elements $a\pm ci$. They give distinct classes $\alpha\in\mathcal A$: if the classes coincided then the quotient of the corresponding matrices would be integral of determinant one and fix $i$. It would represent a unit in $\Z[i]$, forcing $a+ci$ and $a-ci$ to be associates. This requires $ac=0$ or $a=\pm c$, both impossible for an odd prime. Since $M i=i$ and $\gamma\in\Gamma$, each corresponding numerator $(\Theta|_2\alpha)(i)$ vanishes. Thus in the product $B$ the pole order at $i$ is at most $p+1-2=p-1$ in the upper half-plane variable. The pole order of $z$ there is two. This gives $\deg B\le h$ in this case.

All $a_n$ with $h<n<p$ are divisible by $p$. The reversal in \cite[Corollary 3.1]{Sun} reads $W_n\equiv\eta_p27^nW_{p-1-n}\bmod p$. At $n=h$ the factor is $\eta_p\leg3p=\leg{-1}p$ by quadratic reciprocity, so $a_h\equiv0$ if $p\equiv3\bmod4$. This gives the required bound on $\overline P$. At $n=0$ it gives $W_{p-1}\equiv\eta_p$, and
\[
 \frac1p\binom{2p-2}{p-1}=\frac{\binom{2p}p}{2(2p-1)}\equiv-1\pmod p .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{degrees}]
Put $B_1=(B-1)/p$ and $H=A_*+BP$. By Lemma~\ref{hecke} the unit series $X$ satisfies $X\equiv P\bmod p^2$ and
\[
 BX+A_*+C/X\equiv0\pmod{p^4}.
\]
Thus $H\in p^2\Z_p[z]$ and $C\in p^3\Z_p[z]$. Subtract $BP$ and divide by $B$. Reduction modulo $p^3$ gives the first of the following congruences. For the second multiply by $P$, use $P/X\equiv1\bmod p^2$ and expand $B^{-1}$ through its linear term in $p$:
\begin{align}
 X-P&\equiv-H\pmod{p^3},\label{third}\\
 P(X-P)&\equiv-PH+pB_1PH-C\pmod{p^4}.\label{fourth}
\end{align}
Both left sides have zero coefficients below degree $p$ by the definition of $X$. The expressions on the right are polynomials. Dividing by $p^2z^p$ coefficientwise, starting in degree $p$, proves existence and uniqueness and gives $\overline J_p=\overline P R_p$.

Set $c_0=-\eta_p$ and $\beta=[z^d]\overline B_1$. Since $\deg A_*\le h<2h$, extracting degree $2h$ from $H$ gives
\[
 0\equiv[z^{2h}]H/p\equiv c_0+\beta\alpha\pmod p .
\]
Indeed $d+s=2h$ and Lemma~\ref{pole} permits only the pair $(d,s)$ in the product $\overline B_1\overline P$. Both $\beta$ and $\alpha$ are therefore nonzero. This proves $\deg\overline P=s$ and also forces $\deg B=d$. Put $K=2h+d$. The degree of $H$ is at most $K$, with $[z^K]H/p^2\equiv\beta c_0\bmod p$ from the product $BP$. By \eqref{third}, $R_p$ has degree $K-p=d-1$ and leading coefficient $-\beta c_0=\alpha^{-1}$. Consequently $\overline J_p$ is monic of degree $p-2$.

At the next precision let $M_0=4h+d$. In \eqref{fourth} the first term has degree at most $M_0$ and contributes $-p^3\beta c_0^2\bmod p^4$ there. For the second term replace the factor $P$ outside $H$ by a lift of $\overline P$ of degree $s$, since $p^2\mid H$. This gives degree at most $d+s+K=M_0$, with contribution $p^3\beta^2\alpha c_0$. The term $C$ has degree at most $h$. The combined coefficient in degree $M_0$, divided by $p^3$, is therefore
\[
 -\beta c_0^2+\beta^2\alpha c_0=-2\beta=-2\eta_p/\alpha\quad\text{in }\F_p.
\]
It is nonzero. Division by $p^2z^p$ gives the last entry of the table since $M_0-p=2h+d-1<2p$.
\end{proof}

\section{Specialization at the fourth digit}\label{correct}
\begin{proof}[Proof of Corollary~\ref{correction}]
The exact root $Y=\epsilon\lambda^2$ of Proposition~\ref{units} satisfies $Y\equiv P(z_b)\bmod p^2$. Consequently the computation giving \eqref{fourth} works directly with $Y$ and the specialized polynomial coefficients, giving
\[
 P(z_b)(Y-P(z_b))\equiv p^2z_b^p J_p(z_b)\pmod{p^4}.
\]
In detail, $BY+A_*+C/Y\equiv0\bmod p^4$ at $z_b$, and the unit ratio $P(z_b)/Y$ can be replaced by one in the term with $C$. The resulting right side of \eqref{fourth} is a polynomial identity modulo $p^4$ and can be evaluated at any integral argument. As $\lambda^2=t^2-2p-p^2/\lambda^2$, we have
\[
 1/\lambda^2\equiv t^{-2}+2pt^{-4}\pmod{p^2},\qquad
 \lambda^2\equiv t^2-2p-p^2t^{-2}-2p^3t^{-4}\pmod{p^4}.
\]
Dividing the specialized identity by $P(z_b)$ and multiplying by $\epsilon$ proves the assertion.
\end{proof}

\subsection*{Computing the correction}
The inverse series $q(z)$ starts with $z$. As $z(q)=q+12q^2+O(q^3)$ and $F(z)=1-6z+54z^2+O(z^3)$, one has
$1/F(z(q))=1+6q+54q^2+O(q^3)$. Consequently, for $0\le i\le 2h+d-1$,
\[
 [z^i]J_p\equiv
 \frac{[z^{p+i}]\,P\big(F(z)\cdot(1+6q(z)^p+54q(z)^{2p})-P\big)}{p^2}
 \pmod{p^2},
\]
since $p+i<3p$ and the integer numerator is divisible by $p^2$ by Theorem~\ref{degrees}. At $p=5$, $s=d=2$, $\alpha\equiv54\equiv4\bmod 5$ and $\eta_5=-1$. Thus $R_5$ has leading coefficient $4$ in degree one, while $J_5$ has coefficient $15$ in degree five modulo $25$ and is monic of degree three after reduction modulo five.

\subsection*{Scope}
The comparison depends on the CM argument. For example at $p=5$ and $b=1$ one finds $P(-1/11)\equiv21$ and $Q(1)\equiv6\bmod25$ by adding five terms. The sign is $+1$, so agreement modulo five does not lift. The polynomial correction leaves open the problem of explicit arithmetic evaluations of $J_p(z_b)$ across the split primes. The need to divide by a unit prevents direct application of Corollary~\ref{correction} in the inert case.

\clearpage
\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N19/code}.

The accompanying \texttt{verify.py} uses only Python integer arithmetic. Running \texttt{python verify.py} with assertions enabled reproduces the exceptional sums and tests all admissible odd primes up to $401$, giving $680$ comparisons ($528$ in the original seven rows) and $684$ trace checks. At the $21$ primes from $5$ through $83$ it computes the quotient in the variable $q$ through degree $3p$, then subtracts multiples of $z(q)^i=q^i+O(q^{i+1})$ in ascending order to recover the coefficients in $z$. It checks both degrees, both top coefficients and the monic reduction. The same run tests the fourth-order correction at all $84$ split pairs in this range by direct evaluation of both sides.

The CPU code computes $W_n$ and $g_n$ from binomial coefficients. In contrast, the CUDA calculation generates the terms using the recurrences of Lemma~\ref{zero} for indices strictly below $p$, so the denominators are units. An additional CUDA run using \texttt{gpu/residues.cu} at the archive root agreed with the CPU calculation on $4\,658$ admissible pairs from the seven original rows for $3\le p\le5000$. Only the finite exceptional sums in Section~\ref{finish} are used in the proof.

\section*{Provenance statement}
This manuscript draws on the authors' mathematical material. OpenAI's ChatGPT and Codex assisted with derivations, literature searches, drafting, verification code and typesetting. The computations are exact finite checks. No formal verification or independent human review of this version is claimed.

\end{document}